\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=27mm,headheight=15pt]{geometry}
\usepackage{fancyhdr,xcolor}
\definecolor{ink}{HTML}{184961}
\usepackage[colorlinks,allcolors=ink,pdftitle={Extremal primitive sets without doublings}]{hyperref}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}

\newcommand{\ph}{\varphi}
\newcommand{\R}{\mathbb R}
\begin{document}
\begin{center}
{\color{ink}\Large\bfseries Extremal primitive sets with additive relations\\[3pt] and no doublings\par}
\vspace{8pt}
Atsuo Sadahiro\\[2pt]
{\small\href{https://orcid.org/0009-0007-0245-0426}{ORCID 0009-0007-0245-0426} $\cdot$ Version 2 $\cdot$ 27 December 2026}
\end{center}
\begin{abstract}
Let $V$ consist of $t+1$ distinct positive integers with greatest common divisor one. Suppose that $V$ contains no pair $x,2x$ and that the linear relations $a+b=c$ within $V$ have rank $t$. We give a computer-assisted proof that for $t\ge6$ the largest possible element is $13F_{t-5}+9F_{t-6}$ and that the extremizer is unique. The proof studies a determinant for the sum of the two largest elements. A hypothetical first competitor forces a signed Fibonacci recurrence on distinct coordinates. Local Gram determinants prevent collisions, while a divisibility argument prevents termination. Exhaustive set enumeration stops at eight elements. We also give sharp uniform bounds for the maximum and for the sum of the two largest elements, with a second proof independent of the exact extremal formula.
\end{abstract}

\section{The extremal problem}
Call a set satisfying the hypotheses of the abstract \emph{admissible of order $t$}. More precisely, the rows $e_a+e_b-e_c$ for $a+b=c$ in $V$ must have rank $t$ over $\R$. We identify a value with its coordinate label and count representations up to interchange of the summands. Put $F_0=0$, $F_1=1$, $F_{j+2}=F_{j+1}+F_j$ and $\ph=(1+\sqrt5)/2$.

\begin{thm}\label{main}
For $t\ge6$, the maximum $D_t$ of $\max V$ over admissible sets of order $t$ is
\[
 D_t=L_t:=13F_{t-5}+9F_{t-6}.
\]
The unique maximizing set starts with $\{1,4,5,6,7,9,13\}$ and appends the sum of its largest two elements at each step.
\end{thm}

The earlier estimate $L_t\le D_t\le\lfloor\sqrt{F_{2t+1}}\rfloor$ gives the exponential growth rate and leaves the exact problem open \cite[Sections 6--7]{P}. For example, at order nine it gives the interval $[57,64]$. The difficulty is that the rank hypothesis does not require the elements to be generated in increasing order.

For the construction, write the coordinates at $1,4$ as $u,v$. The relations giving $5,6,7,9$ express them as $u+v,2u+v,3u+v,u+2v$. The two sums for $13$ force $v=4u$, proving rank six. Appending the sum of the largest two elements increases rank by one and preserves primitivity. Half the new value lies strictly between those two elements. The successive maxima are $13,22,35,57,92,\ldots$.

\paragraph{Scope and related work.}
The construction, the growth rate and the cases through order eight appear in \cite{P}. The new assertion is optimality and uniqueness for every order. The term \emph{non-doubling step} in addition chains can allow doubling an earlier entry other than the immediate predecessor \cite[p.~267]{Clift}. Here every pair $x,2x$ is excluded, regardless of the choice of equations. Even in the extremal seed, $4$ cannot be generated from smaller entries.

Freitas, Friedland and Porta \cite{FFP} give a relative bound which yields $\max V/\min V\le 2^t$ here, since each row has absolute sum three and the kernel has dimension one. The primitive maximum depends on the normalization. For example, $\{2,3,5,7,8,9,11\}$ has minimum two. Araujo, Balogh and Wang \cite{ABW} bound determinants of zero-one matrices in terms of sparsity. Our signed matrices allow orthogonality even when rows overlap. We first control such overlaps and then use local Gram determinants to force a recurrence on distinct labels.

\paragraph{Sharp uniform consequences.}
Write $M>N$ for the two largest entries of a set of order $n\ge6$. In this paragraph and Appendix~B write $q=\ph^2$. Then
\begin{equation}\label{uniform}
 \max\left\{\frac{M^2}{q^n},\frac{(M+N)^2}{q^{n+1}}\right\}
 \le C_*:=\frac{22^2}{q^7}.
\end{equation}
Equality in the first term requires the order-seven extremizer and equality in the second requires the order-six seed. Both are attained. Indeed, adjoining $M+N$ preserves admissibility as above, so Theorem~\ref{main} gives the sharp order-specific bound $M+N\le L_{n+1}$ with equality only for the prescribed predecessor. The sequence $r_j=L_j/\ph^j$ satisfies
$r_{j+2}=\ph^{-1}r_{j+1}+\ph^{-2}r_j$. These positive weights sum to one, and $r_6<r_7$, so every term after $r_7$ is strictly smaller. Appendix~\ref{alt} proves \eqref{uniform} without Theorem~\ref{main}.

\paragraph{Revision note.}
Version 1 understated the path factor for paths of at least three rows. At four rows the factor is $25/\ph^8$, above $9/\ph^6$. We incorporate the correction in \cite[Sec.~3]{P5} and \cite[Sec.~3]{P6}, including equality in Lemma~\ref{two}. The extremal formula and its equality case are unchanged. The uniform constants are consequences of earlier results, including \cite[Lemma~2]{P3} for the multiple-representation case. The appendix gives an alternative derivation.

\section{Two determinant estimates}
We give the details of the special cases of \cite[Sections 2--4]{P} used below. The general contraction argument of that paper is unnecessary here. For a row family of size $k$ let $H_k$ be its Gram determinant and call $H_k/\ph^{2k}$ its normalized determinant. A family is connected if its graph of nonzero inner products is connected. A row of length squared three is long and a row of length squared at most two is short. All entries are $0,\pm1$.

For a connected independent family, $H_k\le F_{2k+2}$, improved to $F_{2k+1}$ with a short row. In the latter case each connected extension by one row multiplies $H_k$ by at most $\ph^2$, by the inverse diagonal estimate $F_{2k-1}/F_{2k+1}$ in \cite[Section 2]{P} applied at the new size. Thus a connected family costs at most $R=\ph^2/\sqrt5$ in normalized determinant, at most $b_0=2/\ph^2$ with a short row, and at most $c_0=5/\ph^4$ with a short row and size at least two.

\paragraph{Proof of the connected estimates.}
For a connected positive definite Gram matrix of order $n$, each inverse diagonal is at least $q_n=F_{2n}/F_{2n+2}$, improved to $p_n=F_{2n-1}/F_{2n+1}$ in the presence of a short row. These sequences iterate $z\mapsto1/(3-z)$ from $1/3$ and $1/2$. Isolate a diagonal $a$, with complementary block $D$ and connecting column $v$. The inverse entry is $(a-v^TD^{-1}v)^{-1}$. If $a\le2$ this suffices. For $a=3$ a single neighbor leaves a connected block retaining any short row, so induction applies. With at least two neighbors, let $w$ have the signs of $v$ at two nonzero positions and vanish elsewhere. Integrality and positive definiteness bound off-diagonal magnitudes by two. Thus $v^TD^{-1}v\ge(w^Tv)^2/(w^TDw)\ge4/10$, enough since $n\ge3$ and $p_{n-1},q_{n-1}\le2/5$. Starting at a short row when possible and taking connected prefixes gives the determinant bounds by telescoping the reciprocal inverse diagonals. For disjoint groups, the individual bounds multiply by the Gram determinant inequality.

\paragraph{Reductions from the signed determinant estimate.}
We use two square matrices. The first deletes the largest column from an additive row basis (a maximal independent family of additive rows). The second appends the row $S=e_M+e_N$ to such a basis, where $M>N$ are the two largest values. This is deletion of the new largest column after adjoining $M+N$. In either case the absolute determinant is at least the deleted value, since the signed maximal minors before deletion form a nonzero integer multiple of the primitive null vector.

The two support conditions of \cite[Section 3]{P} hold. (H) Any $q$ long rows use at least $q+1$ columns by independence and the positive null vector. (L) The original triples of any $q=2,3,4$ rows use at least $q+2$ labels by the no-doubling argument of \cite[Section 4]{P}. Distinct rows have inner product of magnitude at most one. Indeed two fixed labels and their relative sign determine the third label by sum or positive difference. Two distinct representations of a fixed sum are disjoint.

For (L), on three or four ordered values there are at most one or two sums. Four sums on $z_1<\cdots<z_5$ would require
\[
 z_3=z_1+z_2,\quad z_4\in\{z_1+z_3,z_2+z_3\},\quad
 z_5=z_1+z_4=z_2+z_3,
\]
forcing $z_2=2z_1$ in the first case and $z_1=0$ in the second. Retain the assigned original triples, including the deleted label where applicable.

\paragraph{Orthogonal overlaps.}
Call the Gram components colors. A second graph $J$ joins rows of different colors sharing a column. Their common pair has cancelling products and labels the edge. Initially all rows are ordinary. Process only nontrivial components of $J$ consisting entirely of ordinary rows, recomputing both graphs after each reduction. Replacement rows are marked.

An ordinary pair of columns labels at most one edge among ordinary rows, since three rows on that pair would repeat a relative sign. Along two consecutive edges on three ordinary rows the ends have the same color. The two pairs intersect inside the middle row, and the outside symbols at the ends are distinct by (L). Hence the ends overlap exactly once. An all-ordinary component therefore has two colors. Rows using a shared column form a complete bipartite graph between them. A four-cycle would use at most five original labels, since the fourth row is covered by its incident pairs and the first three use at most five. Thus one side is a singleton. Each shared column occurs on at most two incident edge labels.

At degree three the labels are the three pairs of a triple. Each neighbor must then be a leaf by the incidence bound. Otherwise a component is a path or a cycle. In a cycle successive intersections of labels are distinct and exhaust the row supports, closing as many long rows as columns, contrary to (H).

\paragraph{Path and star reductions.}
On a path of $m\ge2$ rows the labels are $x_1x_2,\ldots,x_{m-1}x_m$ with distinct $x_i$. Only these rows use these columns since any additional user must meet a row of another color there. The resulting block is tridiagonal. Normalize the diagonal to one by row signs. Opposite off-diagonal entries have product $-1$ by orthogonality. Expansion on these columns gives factor $F_{m+1}$ by the two-term determinant recurrence. With $f_m=F_{m+1}/\ph^m$ we have $f_{m+2}=\ph^{-1}f_{m+1}+\ph^{-2}f_m$. Since $f_3<f_4<f_2$, the normalized squared factor satisfies
\[
 f_m^2\le 4/\ph^4\quad(m\ge2),\qquad
 f_m^2\le25/\ph^8=c_0^2\quad(m\ge3).
\]
The second bound is attained at $m=4$.

At a star, normalize the center on its columns to $(1,1,1)$ by column signs. The leaves restrict up to signs to $(1,-1,0),(0,1,-1),(-1,0,1)$. No other row touches these columns. The outside columns of the leaves are distinct by (L) on the center and two leaves. Expansion on the three central columns gives zero coefficient for retaining the center and equal signed coefficients of magnitude three for retaining each leaf. Mark the sum of the outside parts and extract squared factor nine for three removed dimensions. A short leaf leaves a short replacement. If the replacement is long, lifting a family containing it restores three rows and three columns, preserving (H). Marks persist and the remaining ordinary rows are unchanged.

\paragraph{Counting colors.}
Each all-long color must share a column since an isolated square block violates (H). At termination every nontrivial component of $J$ contains a mark. A marked row meets at most two other colors on its support. Two rows meeting a mark on the same pair belong to the same color: their contributions on that pair have equal sign and cannot be cancelled by one further column. Thus three representatives from different colors would have to use the three different pairs. For mutual orthogonality they must share a common outside column, closing four long rows on four columns. A row at distance two from a mark also meets its support, since the two shared pairs intersect in the intervening row. On a longer shortest path to a nearest mark the first three rows are ordinary and the first and third have the same color. Iteration covers the colors of the component by at most three per mark, including the mark's own color.

Assign each all-long color to one covering mark. A star together with its assigned colors contributes at most $K=9R^3/\ph^6=9/(5\sqrt5)$. Colors containing short rows are counted separately. A nonempty square remainder has a short row by (H), so its normalized determinant is at most $b_0$: follow that row through reductions until it belongs to a final short-row color or is removed on a path. All other factors are at most one. This argument applies also after a column expansion leaving unchanged rows satisfying (H) and (L).

\begin{lem}\label{two}
If the maximum of an admissible set has two representations, it is at most $5\ph^{t-4}$.
\end{lem}
\begin{proof}
Include both rows in the basis and delete the maximum. Track the two disjoint short rows. We need cost at most $c_0^2$. A path of size at least three suffices since its factor is at most $25/\ph^8=c_0^2$ and the other factors, after grouping, are at most one. A path of size two with nonempty remainder costs at most $4b_0/\ph^4<c_0^2$ including that remainder. A single path of size two cannot consist of the two disjoint rows.

Without paths, the tracked rows stay distinct since two leaves of a star share a central column and a marked row cannot be replaced. If they end in one color, take a shortest path of $r$ vertices between them in the Gram graph. Its tridiagonal Gram determinant is at most $F_{2r}$: the elimination pivots are maximized by endpoint diagonals two, interior diagonals three, and unit off-diagonal magnitudes. The leading determinants before the last are $F_{2j+1}$. Connected extension gives cost at most $1/\sqrt5<c_0^2$.

In separate colors a star gives cost at most $Kb_0^2<c_0^2$. Without stars both colors have size at least two. Indeed if a tracked row on $x,y$ were isolated, any other row using either column would use both with opposite signs. Exactly one such difference row is required by nonsingularity and uniqueness. These two rows form a path component of $J$, since the difference row has just one other column and no further row uses $x,y$. This contradicts the absence of paths. The two costs are therefore at most $c_0$ each.
\end{proof}

\begin{lem}\label{connected}
For the second matrix of size $t\ge9$, if $(M+N)^2>C\ph^{2t}$ with $C=2797/5000$, then the matrix has connected Gram graph. Every connected subfamily containing $S$ satisfies $H_k>C\ph^{2k}$.
\end{lem}
\begin{proof}
A path with nonempty remainder costs at most $4b_0/\ph^4<C$ including the remainder. An exhaustive path has size at least three and costs at most $25/\ph^8<C$. Indeed no star can precede it, since a mark persists. In fact both endpoints would have to be short, whereas only $S$ is short. Two or more stars cost at most $b_0 K^2<C$ including the surviving short row.

With no paths and at most one star, the remaining row-column incidence graph is connected. All rows except the one carrying $S$ annihilate the restricted positive vector, since a replacement is a signed combination cancelling the removed columns. A separate block would be square by nonsingularity and would annihilate a positive vector. Hence if there are several colors, each meets a nontrivial component of $J$. At termination each such component contains a mark. With one mark the covering argument above gives at most three colors in total. One star thus costs at most $9b_0R^2/\ph^6<C$ including the remainder. Without a mark only one color is possible. The last assertion follows by connected extension.
\end{proof}

\section{The first competing set}
For $t\ge7$, $L_t>5\ph^{t-4}$ by checking $7,8$ and adding. A set reaching $L_t$ thus has a uniquely represented maximum by Lemma~\ref{two}. An unused column is impossible because the kernel is spanned by a positive vector. Removing this maximum decreases rank by one and preserves the gcd. Conversely the largest two entries can always be added.

Through order six we use $(\max V)^2\le b_0\ph^{2t}=2\ph^{2t-2}$ from the first square matrix and the short-row bound above. We take positive orders throughout. At order one there is no sum, and at order two there is at most one sum. At orders three through five no admissible sets occur.
\[
\begin{array}{c|rrrrr}
 t&3&4&5&6&7\\ \hline
 \text{cutoff}&3&5&9&15&22\\
 \text{subsets}&0&1&84&6435&319770\\
 \text{admissible}&0&0&0&2&25
\end{array}
\]
At order six the other set is $\{2,3,5,7,8,9,11\}$. Only the stated seed has top pair sum at least 22, proving the cutoff at seven before its enumeration. Only the prescribed order-seven set has top pair sum at least 35. This proves the theorem through order eight.

Suppose $t\ge9$ is the first order at which a different set reaches $L_t$. Delete its maximum. Write $s=t-1$ and let $M>N$ be the largest entries left. Then $M+N\ge L_t$. If $M$ has a unique representation, deletion gives $N\le L_{s-1}$ and $M\le L_s$. Equality throughout forces the prescribed set. Thus $M$ has at least two representations. In any basis selected from the additive rows, each column other than $M$ occurs at least twice. Indeed deleting a column occurring only once and its row preserves the gcd by sum or difference and leaves rank $s-1$. Here the column removed is different from $M$. If it is $N$ then $M\le L_{s-1}$, and otherwise both top entries remain, again giving $M+N\le2L_{s-1}<L_t$.

Use the second matrix throughout. Since $57^2>C\ph^{18}$ and $92^2>C\ph^{20}$, addition gives $L_t^2>C\ph^{2t}$. Lemma~\ref{connected} applies. The minimum integers allowed for $H_k$ at $k=4,5,6,7,8$ are respectively $27,69,181,472,1235$.

\paragraph{Local computations.}
For a fixed connected family with Gram matrix $G$, an extra long row with inner product vector $w$ gives
\[
 H_{k+1}=\det(G)(3-w^TG^{-1}w).
\]
For several rows the product of the individual residual squared lengths bounds the joint multiplier. To check the finite lists below, enumerate the restrictions to the existing columns with entries $0,\pm1$ and support size one to three. Before sign changes there are at most two positive entries and one negative entry. Neither $M$ nor $N$ can be an addend once $N+(M-N)=M$ has been selected. Reject inner products of magnitude above one. Apply the lower bound only for $w\ne0$. This procedure may retain infeasible rows. The appendix specifies the finite checks using rational arithmetic.

\section{Forcing a difference}
We write labels for unit vectors in rows. Put $d=M-N$. If $d$ is absent, both $M,N$ have at least two representations. Choose two for each. Within each pair the inner product is one. Between pairs it is zero or one. Adjoin $S$, which has inner product $-1$ with each. The sixteen abstract choices (including the unrealizable all-ones case) give determinants $54,60,64$. Positivity allows basis extension and all values contradict $H_5\ge69$.

Hence $d$ is present. Choose rows
\[
 D=N+d-M,\qquad X=x+y-M,\qquad Y=u+v-N.
\]
Here $d<x<y<N$ and $Y$ exists by the column condition. In order $S,D,X,Y$ the Gram matrix is
\[
 G=\begin{pmatrix}
 2&0&-1&-1\\0&3&1&h\\-1&1&3&j\\-1&h&j&3
 \end{pmatrix}.
\]
Here $h=0$ if $Y$ uses $d$, and $-1$ otherwise. The overlap $j$ is zero or one. If $h=0$, a shared summand would force $2d$ as the other summand in $X$. The cases $(h,j)=(-1,1),(-1,0),(0,0)$ give determinants $24,28,31$. Each choice extends to a basis and the first is excluded. In what follows, each time we enlarge a specified independent family of additive rows, we may choose a basis containing that family. The determinant bound holds for every such choice.

Some additional basis row must meet $X$ nonorthogonally. Otherwise no additional row uses $M$, and the only possible further use of $x,y$ is their difference row, required by nonsingularity. Expanding on those columns removes two rows with factor two. The remaining square matrix retains $S$ and the support conditions, giving cost at most $4b_0/\ph^4<C$. The same reasoning applies to $Y$ when $h=-1,j=0$ and no additional row uses $N$.

For determinant 28, testing $w\in\{0,\pm1\}^4$ gives only three nonzero choices up to sign with $H_5\ge69$. They meet just $D,X,Y$ respectively, giving $72,71,71$. No additional row uses $M$ or $N$, since then it would meet $S$. We need contacts with $X,Y$ as above, and with $D$ because $d$ must occur again. These are three distinct rows, so
\[
 H_7\le72\cdot71^2/28^2<472.
\]

In the remaining case write $Y=d+a-N$. If all further rows avoid $d,N$, delete those columns and $D,Y$. The remaining values have rank $s-2$ and gcd at most two since $M-a=2d$ and $N=d+a$. Hence $M+N<2M\le4L_{s-2}<L_t$. The last inequality follows from $L_{s-1}>3L_{s-2}/2$.

The value $b=|a-d|$ is positive and smaller than $N$. It cannot equal $a$ or $d$, since that would force a doubling. Suppose $b$ is absent. An additional row meeting $d$ or $N$ avoids $M$. If it uses $N$, it avoids $d,a$ by uniqueness of the complementary summand. Otherwise it uses $d$ but avoids $a$, since the sum gives $Y$ and the difference is absent. The restriction test on $(M,N,d,a,x,y)$ leaves only $H_5=70$ with zero contact with $X$. Any row meeting $X$ nonorthogonally gives at most 78 by the four-entry test. Thus $H_6\le70\cdot78/31<181$. This proves that $b$ is present.

\section{When the difference is a summand}
Put $\epsilon=\operatorname{sign}(a-d)$ and adjoin $Z=d-a+\epsilon b$ to the four rows above. Suppose $b$ is a summand of $M$ in $X$. Then $b>d$, so $a>2d$ and the other summand is $3d$. Write $U=b$, $W=3d$. The five rows have Gram determinant $H_5=76$, so we can extend the additive rows to a basis. The restriction test gives the following possibilities for a row touching these six columns, up to sign.
\[
\begin{array}{c|rrr}
 \text{restriction}&W&U-W&a+U-W\\ \hline
 H_6&188&197&196
\end{array}
\]
The last forces $a+U=W$, hence $a=2d$, and is impossible.

\begin{lem}\label{boundary}
Suppose $k$ rows including $S$ use $k+1$ columns and the remaining rows touch at most two of these columns. Their restrictions to the two columns have rank two.
\end{lem}
\begin{proof}
There are $t-k$ remaining rows and $t-k-1$ new columns. If the old columns contribute at most one dimension, the new columns must be independent and their span disjoint from the old contribution, by row independence. But the remaining rows annihilate the positive value vector, so a positive combination of new columns lies in that intersection. If there are no new columns, a remaining additive row cannot fit on two labels.
\end{proof}

We therefore need a row $P$ of type $U-W$ and a row $Q$ of type $W$, oriented as displayed. For $\langle P,Q\rangle=-1,0,1$ the determinants $H_7$ are $430,486,390$. Hence the rows are orthogonal. They share $W$ and must share the new label $z$ of $P$, with $Q$ using one more new label $w$.

From this point any row added to a connected extension of these seven rows can meet at most one previous row nonorthogonally. Otherwise a signed sum of two such rows has squared length at most eight and inner product two with the added row. Projection costs at least $1/2$ in squared length. The multiplier is at most $5/2$, impossible since $486(5/2)<C\ph^{16}$ and normalized determinants cannot increase.

No further row touches $U,W$. The pair type is unique. Another row of type $W$ would already meet $X$ nonorthogonally and must be orthogonal to $P$. It therefore uses $W,z$ with the relative sign of $Q$, determining $Q$ itself.

Now only $z,w$ are accessible among the old columns. A row using just $z$ there would meet both $P,Q$ nonorthogonally. One using both meets $P$ and must be orthogonal to $Q$, fixing the relative sign. A row using just $w$ meets $Q$. Lemma~\ref{boundary} forces both types. Add the pair type first. The single type must be orthogonal to it since it already meets $Q$. More explicitly, the pair row meets the preceding $P$ alone and the single row meets the preceding $Q$ alone among the seven or more rows already selected. Their shared column $w$ requires a second shared column to cancel its contribution. Again two fresh labels are required, and the uniqueness argument excludes any other use of $z,w$. Repeating this step requires infinitely many labels, a contradiction.

\section{A signed Fibonacci recurrence}
We are left with seven distinct columns $M,N,d,a,x,y,b$. The same five rows $S,D,X,Y,Z$ give $H_5=81$. Fix a basis containing $D,X,Y,Z$ for the rest of the proof. For each sign $\epsilon$ the restriction test has two consequences.
\begin{enumerate}
\item The only surviving restriction meeting $M,N,d$ is $-\epsilon d+\epsilon a+b$. Its value is $2b$, so it is impossible.
\item Any further row meeting $a$ uses $b$ with coefficient $\epsilon$ times that of $a$.
\end{enumerate}
Such a row must exist. Otherwise remove $M,N,d,a$ and the four additive rows. The remaining $m=t-4$ values have rank $m-1$. Hence $m\ge7$ by the small cases after dividing by their gcd $g$. As $M=x+y=3a-2\epsilon b$, we have $g\mid3a$ and then $g\le3$ by primitivity. After division, appending the largest pair sum gives an admissible set of order $m$. Minimality of $t$ implies
\[
 L_t\le M+N<2M\le6L_m<L_{m+4},
\]
where $L_{m+4}=5L_m+3L_{m-1}$.

Set $u_0=a$, $u_1=a-d$, $u_2=2a-d$. A signed label $u$ denotes the column $|u|$ with its coordinate vector multiplied by $\operatorname{sign}(u)$. We have rows
\[
 T_1=a-d-u_1,\qquad T_2=a+u_1-u_2.
\]
The first is $-Z$. In the second, the coefficients at $a,b$ are fixed up to an overall sign, so the third label must be $|a+\epsilon b|$. This label is nonzero and distinct from $a,b$ because a long additive row uses three distinct labels. It cannot be $M,N,d$ by the restriction test. The second row is unique up to sign, so other rows now avoid $a$ as well.

\paragraph{The first possible collision.}
If $|u_2|$ is one of $x,y$, call it $p$ and call the other $q$. Then $p>d$ implies $a>d$ and $u_2=p$. The six rows $S,D,X,Y,T_1,T_2$ give $H_6=185$. Testing restrictions on $p,q,b$ with arbitrary signs leaves only $p-q$ and $p-q+b$ up to sign, giving $474,484$ respectively. Both cannot occur since their inner product would have magnitude two. Each type determines at most one row. Thus the remaining restrictions have rank at most one. The dimension argument of Lemma~\ref{boundary} still applies: with $t-7>0$ new columns, it uses only the rank of the old contribution. This gives a contradiction.

\paragraph{Inductive assertion.}
For $i\ge2$ put $u_i=u_{i-2}+u_{i-1}$. We show that the $k=i+4$ rows
\[
 S,D,X,Y,T_1,\ldots,T_i,\qquad T_j=u_{j-2}+u_{j-1}-u_j\quad(j\ge2)
\]
occur in the fixed matrix up to signs, use $k+2$ distinct columns, and leave only $x,y,U=u_{i-1},W=u_i$ accessible to further rows. This holds for $i=2$ with $H_6=209$. The families are connected: $T_1,T_2$ meet $D,Y$ respectively and each later row meets the row two positions earlier.

\begin{lem}\label{shape}
Under the inductive assertion, any further row using $U$ is $T_{i+1}$ up to sign and introduces a new column.
\end{lem}
\begin{proof}
Orient the row with coefficient one on the signed coordinate $U$. Coefficient $-1$ on $W$ gives inner product two with $T_i$. For $i=2,3$, test $(j,l,1,m)$ on $x,y,U,W$ with at most three nonzeros. All such rows meet $T_i$ or $T_{i-1}$. Only $(0,0,1,1)$ survives, with determinants $547,1429$ respectively.

For $i\ge4$, consecutive $T$ rows are orthogonal, those two apart have inner product $-1$, and those farther apart are disjoint. If the $W$ coefficient vanishes, the inner products with the last four rows have absolute values $0,0,1,1$ in order. Their Gram matrix splits into two blocks with diagonals three and off-diagonal $-1$. The squared projection is $3/8+3/8$. If the $W$ coefficient is one and the third column is $x$ or $y$, use the orthogonal blocks $(T_{i-1},T_{i-3})$ and $(X,S)$. The squared projection is $3/8+2/5$. In either case the multiplier is at most $9/4$. This contradicts $209(9/4)<C\ph^{14}$ and monotonicity of normalized determinants. The remaining possibility uses $U,W$ with equal signed coefficients. No previous column other than $x,y,U,W$ is accessible, and the third label must be distinct from both $|U|$ and $|W|$. It therefore introduces a new column of absolute value $|U+W|$.
\end{proof}

\begin{lem}
Some further row uses $U$.
\end{lem}
\begin{proof}
Otherwise keep only $x,y,W$ among the old columns, deleting $r=i+3$ columns and the $r$ selected additive rows. The remaining $m=t-r$ values have rank $m-1$, since the remaining additive rows are independent and unaffected. We have $m\ge3$, hence $m\ge7$ by the small cases. Their gcd $g$ divides both $M=x+y$ and $W$. Rewriting $M=3a-2u_1$ by the recurrence gives
\[
 M=(-1)^{i+1}(F_{i+3}U-F_{i+2}W).
\]
Indeed this starts at $i=1$ and the next step substitutes $U=u_{i+1}-W$. Thus $g\mid F_r U$. Running the recurrence backwards recovers $a,u_1$, hence $d=a-u_1$, $N$ and $M$, as integral combinations of $U,W$. Thus $g$ divides $F_r$ times every original value, and primitivity gives $g\mid F_r$.

Divide by $g$ and append the largest pair sum. Since $m<t$ we get $x+y\le gL_m$. Consequently
\[
 L_t\le M+N<2M\le 2F_rL_m<L_{m+r}=L_t.
\]
The strict inequality follows from $L_{m+r}=F_r L_{m+1}+F_{r-1}L_m$, $L_{m+1}>3L_m/2$ and $F_{r-1}\ge F_r/2$.
\end{proof}

The new row is unique by its relative signs on $U,W$. Thus all other rows avoid $U$, establishing the next inductive assertion. A finite matrix cannot supply arbitrarily many distinct columns. This finishes the proof of Theorem~\ref{main}.

\appendix
\section{Finite checks for the exact formula}
The following instructions specify the computations independently of software. All comparisons can use rational arithmetic, with
\[
 p=1618033988/10^9 < \ph < q=1618033989/10^9.
\]
These inequalities follow by evaluating $z^2-z-1$. For each cutoff $B$ of order $n=3,\ldots,6$, check $B^2<2p^{2n-2}$ and $2q^{2n-2}<(B+1)^2$. The cutoff at order seven follows separately from the order-six result and Lemma~\ref{two}.

\paragraph{Small sets.}
Enumerate all $(n+1)$-subsets of $\{1,\ldots,B\}$ for each row of the order table, rejecting a nonunit gcd or any pair $x,2x$. For each unordered pair of distinct entries, include its additive row if its sum occurs. Omit the column of the least entry: any row combination supported there must vanish by orthogonality to the positive vector. Keep rank $n$ by exact elimination. The counts in Section 3 use $326290$ subsets in total before rejection. In orders six and seven also retain the lists filtered by largest entry at least $L_n$ and by top pair sum at least $L_{n+1}$. Each filter returns only the prescribed set.

\paragraph{Local tests.}
Form the row matrix $A$ in the displayed order at each stage, using zero entries for all unused labels, and put $G=AA^T$. When testing abstract inner products in Section 4, use all nonzero vectors of $\{0,\pm1\}^4$. When testing column restrictions instead, enumerate nonzero vectors $r$ of support size at most three on the indicated labels, padding other columns with zeros. Form $w=Ar$ and discard any vector with $|w_j|>1$. For $w\ne0$ discard if
\[
 \det(G)(3-w^TG^{-1}w)\le C p^{2(k+1)},\qquad k=\text{number of rows of }A.
\]
Using the lower endpoint can only retain extra possibilities. The diagonal three includes any entries on fresh labels. For $w=0$ retain the restriction without a threshold test.

\begin{itemize}
\item In Sections 4--5 and the first test of Section 6, use the original additive orientation of the extra row. Impose the sign counts in Section 3. Use $(M,N,d,a,x,y)$ for the last case of Section 4, appending $b$ only when distinct in Section 6. For Section 5 replace $x,y$ by $U,W$. The two-row test uses the restrictions $U-W,W$ with mutual inner product $-1,0,1$.
\item For the collision in Section 6 use the three columns of the two summands and $b$. Allow either sign at every occupied position. For the first two induction steps use $(x,y,U,W)$ with $U$ coefficient one. In these tests take the coordinates of signed labels in their signed basis, so $T_1$ has coefficients $1,-1,-1$ on $a,d,u_1$ regardless of the sign of $u_1$.
\end{itemize}
The uniform step for $i\ge4$ follows from the projection argument of Lemma~\ref{shape}.

\section{A direct proof of the uniform bounds}\label{alt}
This argument uses the connected estimates and the \emph{first} path or star reduction of Section~2. It does not need the covering argument, Lemmas~\ref{two} and~\ref{connected}, or the extremal formula. Here $q=\ph^2$ and $p$ counts elements, so the order is $p-1$. We prove \eqref{uniform} by induction on $p$, proving first at each $p\ge8$ that a multiply represented maximum satisfies
\begin{equation}\label{alternate}
 M^2/q^{p-1}\le A_*:=89^2/q^{10}<C_*.
\end{equation}
Equality here occurs only at
\[
 \{3,10,13,16,19,23,33,35,54,56,89\}.
\]
This is the seed of order ten from \cite{P3}. It has rank ten and $33+56=35+54=89$. The restriction $p\ge8$ matters since $13^2/q^6>A_*$.

\paragraph{Starting values and deletion.}
Hadamard's inequality for the maximal minors gives $M^2\le3^{p-1}$. Enumeration up to this bound gives no admissible set for $2\le p\le6$, and exactly the two seven-element sets of Section~3. This test is independent of Lemma~\ref{two}. Their maxima are 13 and 11 and their top sums are 22 and 20. Suppose $p\ge8$.

If $k$ columns occur in only $k$ basis rows and the restriction has absolute determinant $\Delta>0$, delete these rows and columns. The remaining rows are independent and have full admissible rank. The gcd of the remaining values divides $\Delta$, by multiplying the deleted system by its adjugate and using primitivity. Thus on at least two remaining labels the maximum and top sum are at most
\[
 \Delta\sqrt{C_*}\ph^{p-k-1},\qquad
 \Delta\sqrt{C_*}\ph^{p-k},
\]
respectively. If $M$ has a unique representation, deleting it leaves a primitive set and $M$ is bounded by its top sum. Equality requires adjoining 22 to the seven-element seed. Adding the bounds on $M$ and $N$ gives the top-sum estimate, strictly since equality would require $M/N=\ph$.

\subsection{The maximum with several representations}
Choose a basis with two representations and delete the $M$ column to form the first square matrix. If colors overlap, apply one path or star reduction. In the original equations a path deletes $m$ labels with factor $F_{m+1}$. For a star replace one leaf by the signed sum of the three leaves before deleting the center and two leaves. Restoring $M$ gives three distinct outside labels by (L), at most one of them $M$. The surviving signed triple annihilates the positive vector and so is an additive row up to sign. The deletion factor is three. In both cases $M$ remains. With at least two labels left, induction gives respective upper bounds $4C_*/q^2$ and $9C_*/q^3$ for $M^2/q^{p-1}$, both strictly below $A_*$.

If only $M$ remains, we have a path of $m=p-1$ rows. Both endpoints use $M$ in the original equations. Row and column signs put the diagonal at one, the upper diagonal at one and the lower at minus one. Dividing the signed coordinates by $M$ gives
\[
 v_1+v_2=1,\quad v_{j+1}=v_{j-1}-v_j\ (2\le j<m),\quad
 v_m-v_{m-1}=\pm1 .
\]
Primitivity makes $M$ the least common multiple of the reduced denominators. Solving both endpoint choices gives
\[
\begin{array}{c|cccc}
 m&7&8&9&10\\ \hline
 M\ (-,+)&7,3&17,17&5,11&89,89
\end{array}
\]
At seven and nine there is a zero or repetition in absolute values. At eight the labels include 3 and 6. Both choices at ten give the displayed set. For $m\ge10$ use $M\le F_{m+1}$ and the convex recurrence for $f_m$ with $144^2/q^{11}<A_*$.

Without overlaps each color is a separate square block containing a short row. Two short rows in a block give cost below $1/\sqrt5$ by taking a shortest path between any two short rows. Indeed its Gram determinant on $r$ rows is $F_{2r}$ by tridiagonal expansion. With only one short row a block has size at least six by (L) applied to the remaining long rows and by support size for blocks of size one or two. Starting from the short row, six connected rows cost at most $F_{13}/q^6=233/q^6$ and extensions decrease cost. A single block contains two short rows. With several blocks the total cost is at most $(233/q^6)^2<A_*$. This proves \eqref{alternate}.

\subsection{Forcing contacts with the top three equations}
Assume $(M+N)^2/q^p\ge C_*$. In any basis including two representations of $M$, the second square matrix is connected. Indeed a separated incidence block avoiding $S$ would be singular. All rows touching $M,N$ have the color of $S$, since the only row using both also meets another representation of $M$. Thus any overlap between colors gives a first path or star deletion on lower labels, keeping both top values, with cost at most $4C_*/q^2<C_*$. Consequently any connected $k$-row family containing $S$ satisfies
\begin{equation}\label{cutoff}
 H_k\ge484q^{k-7},\qquad\text{strictly if }k<p.
\end{equation}
Here and below we may extend any prescribed independent additive rows containing the two representations to a basis. A column used just once in the additive basis is impossible by deletion. For $N$ use $M+N<2M$, giving cost below $4C_*/q^2$; for a lower label the bound is $C_*/q$.

The selection calculation of Section~4 now applies directly. Without $d=M-N$ there are two representations each of $M,N$ and $H_5\le64<484/q^2$. Take $D,X,Y$ as there. For \emph{every} choice, overlap of the summands of $X,Y$ either forces a doubling or yields $H_4=24<484/q^3$. Prefer $Y=d+a-N$ when available. The remaining alternatives have $H_4=31$ with this choice and 28 otherwise. Each further representation of $M$ or $N$ uses two fresh summands by disjointness and the preference rule. It gives $H_5=64$ or 60 respectively. All the tested families have positive Gram determinant, so the basis choices are justified.

Call the other additive rows external. A root is an external row with a nonzero inner product with at least one of $D,X,Y$. Each of these three positions must be met. For $X$, or for $Y$ in case 28, missing contact means the summands occur externally only as a difference. Its unique row permits deleting both with factor two, giving cost at most $4C_*/q^2$. No reuse would leave a singly used column. Missing $D$ in case 28 leaves $d$ singly used.

In case 31, missing $D$ permits deleting $N,d$ with factor two. Use $2(M+N)=2M+(M+a)$ and the remaining maximum and top sum. Missing $Y$ requires the unique external difference row $d-a-b$ with $b$ signed. Delete $M,N,d,a$ with factor three and use $3(M+N)=5M-b$, where $M=x+y$ is bounded by the remaining top sum. The two costs divided by $C_*$ are at most
\[
 (1+2/\ph)^2/q^2,\qquad (5+1/\ph)^2/q^4,
\]
both less than one.

\subsection{Minimal covers}
Select an inclusion-minimal family of roots meeting all three positions. Each has a private position, so at most three are needed. Orient the first nonzero contact positively. The 13 possible triples are the nonzero vectors in $\{0,\pm1\}^3$ modulo sign. Choose subsets of size $j$ with full support union and a private position per member. Fill in each pairwise inner product independently from $0,\pm1$. To the initial Gram matrix adjoin these rows with diagonal three, zero contact with $S$ and the prescribed contacts. Each family is connected. The table gives the counts per initial type, the largest determinant and all survivors of \eqref{cutoff}.
\[
\begin{array}{c|r|rr|l}
 j&\text{count}&\max H_{4+j}\ (28)&\max H_{4+j}\ (31)&\text{survivors (all 31)}\\ \hline
 1&4&64&67&\text{none}\\
 2&54&169&196&185,196\\
 3&27&460&523&523
\end{array}
\]
All surviving roots are mutually orthogonal. We name a contact by its nonzero positions with signs. For Gram matrix $G$ write $w=(1,-1,-1,0,\ldots,0)^T$ for the $M$ column. Necessarily $g=\det(G-ww^T)\ge0$. If $g=0$, then $w^TG^{-1}w=1$, so $e_M$ lies in the row span. Evaluating its expansion on the value vector gives $M/(M+N)=(G^{-1}w)_1$.

At 196 the contacts are $Y,D+X$, and $g=0$ gives $4/7$, forcing $a=2d$. At 185 the contacts are $X-Y,D$. A connected seventh row gives $H_7<185q<485$, contradicting strictness at seven.

At 523 the contacts are $Y,X,D$. For another root test all 13 triples with all 27 contacts against those three roots. Only
\[
 (H_8,g)=(1311,-15),(1329,-60),(1288,-20),(1280,0)
\]
pass the size test. The last gives $M/(M+N)=5/8$, forcing $d=2a$. Thus these three roots are all the roots.

\subsection{The three orthogonal roots}
On the $p-2$ lower columns let $U$ consist of all $p-4$ external rows. Let $T$ have rows $d,a,x+y$ in coordinate notation. The contacts of the three roots against $T$ and the Gram matrix projected onto $\ker U$ satisfy
\[
 V=\begin{pmatrix}0&1&0\\0&0&1\\1&-1&0\end{pmatrix},\quad
 P=T(I-U^T(UU^T)^{-1}U)T^T
 \preceq P_0=\operatorname{diag}(1,1,2)-V^TV/3 .
\]
Here $P_0$ projects away just the three roots. Put $z=(2,-3,1)^T$ and $J(P)=z^T\operatorname{adj}(P)z$. The full Gram determinant equals $\det(UU^T)J(P)$. Indeed the lower parts of $D,X,Y$ are $BT$ with rows of $B$ given by $(1,0,0),(0,0,1),(1,1,0)$. Projecting away $S$ and the external rows leaves Gram matrix $B(P+zz^T/2)B^T$. Now $|\det B|=1$, $\det P=0$ by nullity two, and $S$ has squared length two. The quantity $J$ equals $\|z\|^2$ times the determinant of the restriction to $z^\perp$, so $J(P)\le J(P_0)=19$.

Every component of the Gram graph on external rows contains a root by connectivity. With at most two components the normalized determinant is at most $19R^2/q^4<C_*$. With three components, $d,d+a,x+y$ have contacts in separate components. Upon projection onto $\ker U$ all three are nonzero by evaluation on the lower value vector. The last is orthogonal to the first two, by disjoint supports and the block inverse. Thus the first two are collinear. Their projected Gram matrix has off-diagonal one for the same reason and second diagonal at most $2-1/3$, by contact with the first root. Hence $d/N\ge3/5$, so $M/(M+N)\ge8/13$. By \eqref{alternate} the top-sum cost is at most $169A_*/(64q)<C_*$. This contradiction completes the induction.

\paragraph{Checks for this appendix.}
The accompanying \texttt{uniform.py} generates the seven tables from scratch. It uses integer determinants, rational ranks and comparisons in $\mathbb Q(\sqrt5)$ for \eqref{cutoff}. Other comparisons use rational endpoints $2.6180339887498948<q<2.6180339887498949$. The finite tests concern only the displayed bounded cases; induction handles arbitrary orders.

\paragraph{Author disclosure.}
OpenAI's ChatGPT generated the mathematical arguments, manuscript and verification code under the author's direction. The checks described here are internal and do not constitute independent peer review or formal verification.

\end{document}